\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[shortlabels]{enumitem}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Constraint satisfaction problems without a weak near-unanimity polymorphism are not closed under any invertible-map equivalence},pdfauthor={Timothy Werby}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\LA}{\mathrm{LA}}
\newcommand{\IM}{\equiv^{\mathrm{IM}}}
\newcommand{\CFI}{\mathrm{CFI}}
\newcommand{\EQ}{\mathrm{EQ}}
\newcommand{\OR}{\mathrm{OR}}
\newcommand{\ONE}{\mathrm{ONE}}
\newcommand{\NAND}{\mathrm{NAND}}
\newcommand{\Cset}{\mathrm{Cs}}
\newcommand{\pr}[1]{\mathsf{#1}}

\title{Constraint satisfaction problems without a weak near-unanimity polymorphism are not closed under any invertible-map equivalence}
\author{Timothy Werby\\ {\small Independent Researcher, San Francisco}\\ {\small ORCID 0009-0007-6424-8303}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Let $B$ be a finite relational structure with no weak near-unanimity polymorphism. We show that for every $k\ge2$ there are two instances of $\mathrm{CSP}(B)$, one satisfiable and one not, that satisfy the same sentences of the infinitary $k$-variable logic $\LA^k(\PP)$ with quantifiers for all linear-algebraic operators over all prime fields. So the satisfiable instances are closed under the invertible-map equivalence $\IM_{k,Q}$ for no $k$ and no set $Q$ of primes, and $\mathrm{CSP}(B)$ is not definable in $\LA^\omega(\PP)$, nor in rank logic with all primes. This answers the second of two questions of Dawar (ICALP 2024), in its form with weak near-unanimity polymorphisms. The main step is a first-order reduction of dimension $3$ from the Cai--F\"urer--Immerman structures over the rings $\Z_{2^i}$, $i\ge2$, of Lichter and of Dawar, Gr\"adel and Lichter to one fixed NP-complete Boolean constraint satisfaction problem, the same for every $i\ge2$; reductions by primitive positive formulas (pp-constructions) then carry it to every template without a weak near-unanimity polymorphism.
\end{abstract}

\section{Introduction}

A constraint satisfaction problem $\mathrm{CSP}(B)$ is given by a finite relational structure $B$, the template; an instance is a finite structure $I$ in the same signature, and it is satisfiable if there is a homomorphism $I\to B$. The elements of an instance are called its variables and the tuples in its relations its constraints; a homomorphism $I\to B$ is then an assignment of values in $B$ to the variables that satisfies every constraint. By the dichotomy theorem of Bulatov~\cite{Bul17} and Zhuk~\cite[Thm.~1.4]{Zhu17}, $\mathrm{CSP}(B)$ is solvable in polynomial time if $B$ has a weak near-unanimity (WNU) polymorphism and is NP-complete otherwise. A \emph{polymorphism} of $B$ is a map $f:B^k\to B$ such that applying $f$ coordinatewise to any $k$ tuples of a relation of $B$ gives a tuple of that relation, and the \emph{core} of $B$ is a smallest substructure of $B$ to which $B$ has a homomorphism; it is unique up to isomorphism. Here a $k$-ary operation $f$ with $k\ge2$ is a WNU operation if $f(y,x,\dots,x)=f(x,y,x,\dots,x)=\dots=f(x,\dots,x,y)$ for all $x,y$; as in~\cite[Sect.~1]{Zhu17} and~\cite[Sect.~4.4]{BKW17}, it need not be idempotent, and $B$ has a WNU polymorphism if and only if the core of $B$ has one, and if and only if the core of $B$ has an idempotent one~\cite[Sect.~1]{Zhu17}. This is the reading throughout; with idempotence required, a template whose core is a single element can lack a WNU polymorphism. The invertible-map equivalences $\IM_{k,Q}$ of Dawar and Holm~\cite{DH17} refine, for every nonempty set $Q$ of primes, the Weisfeiler--Leman equivalences by linear algebra over the prime fields of characteristic in $Q$, and Dawar, Gr\"adel and Pakusa~\cite{DGP19} showed that $\IM_{k,Q}$ is equivalence in an infinitary $k$-variable logic $\LA^k(Q)$ with quantifiers for all linear-algebraic operators over these fields. Logics with linear-algebraic operators, rank logic the most studied of them, arose in the search for a logic that captures polynomial time on finite structures; unlike counting logics, they can solve systems of linear equations over prime fields~\cite[Sect.~1]{DGL23}. A CSP that is not definable in $\LA^\omega(\PP)$ is beyond all of them, by an observation of Dawar, Gr\"adel and Lichter recalled after Theorem~\ref{thm:main}. Dawar~\cite[p.~1:6]{Daw24} asks whether for every tractable CSP there is a $k$ such that the satisfiable instances are invariant under $\IM_k$, and conversely whether every CSP whose template has no near-unanimity polymorphism, ``those that we know to be NP-complete'', is invariant under $\IM_k$ for no $k$ (``invariant'' meaning that the class of satisfiable instances is closed under $\IM_k$); here $\IM_k$ is taken over a fixed set of primes~\cite[p.~1:4]{Daw24}. He writes ``near-unanimity polymorphism''; we read his description of the second class as the CSPs known to be NP-complete as meaning the WNU condition of the dichotomy theorem, and we answer the second question in that form.

\begin{theorem}\label{thm:main}
Let $B$ be a finite relational structure with no WNU polymorphism. For every $k\ge2$ there are instances $I$ and $J$ of $\mathrm{CSP}(B)$ such that $I$ is satisfiable, $J$ is not, and $I\IM_{k,\PP}J$, where $\PP$ is the set of all primes. Consequently, for every $k\ge2$ and every set $Q$ of primes the class of satisfiable instances of $\mathrm{CSP}(B)$ is not closed under $\IM_{k,Q}$, and $\mathrm{CSP}(B)$ is not definable in $\LA^\omega(\PP)=\bigcup_k\LA^k(\PP)$.
\end{theorem}

Here $I\IM_{k,Q}J$ means that $I$ and $J$ satisfy the same sentences of $\LA^k(Q)$ (Section~\ref{sec:prelim}). Dawar, Gr\"adel and Lichter observe that $\LA^\omega(Q)$ encompasses every extension of first-order or fixed-point logic by linear-algebraic operators over fields of characteristic in $Q$, rank logic among them~\cite[Sect.~1]{DGL23}; so Theorem~\ref{thm:main} also shows that $\mathrm{CSP}(B)$ is not definable in rank logic with rank operators over all prime fields. Every sentence of $\LA^1(Q)$ is a sentence of $\LA^2(Q)$, so the instances for $k=2$ also show that the satisfiable instances are not closed under $\IM_{1,Q}$; closure thus fails for every $k\ge1$.

\paragraph{Scope.} The instances are images of the structures of~\cite{DGL23}, and no bound on their size in terms of $k$ is given here. This does not answer the first question (whether every CSP with a WNU polymorphism is closed under some $\IM_{k,Q}$), and it does not give that $\mathrm{CSP}(B)$ is outside polynomial time.

The core of the proof is one fixed template. Let $T$ be the Boolean structure with the relations
\begin{gather*}
\EQ=\{(0,0),(1,1)\},\qquad \OR_3=\{(z,y,x)\in\{0,1\}^3: z=y\vee x\},\\
\ONE=\{1\},\qquad \NAND=\{0,1\}^2\setminus\{(1,1)\}.
\end{gather*}
$\mathrm{CSP}(T)$ is NP-complete: $x'=\neg x$ is expressed by $\NAND(x,x')\wedge\OR_3(z,x,x')\wedge\ONE(z)$, and a clause $\ell_1\vee\ell_2\vee\ell_3$ by $\OR_3(z_1,\ell_1,\ell_2)\wedge\OR_3(z_2,z_1,\ell_3)\wedge\ONE(z_2)$, so 3-SAT reduces to it.

\begin{theorem}\label{thm:T}
For every $k\ge2$ there are instances $I_k$ and $J_k$ of $\mathrm{CSP}(T)$ such that $I_k$ is satisfiable, $J_k$ is not, and $I_k\IM_{k,\PP}J_k$.
\end{theorem}

\paragraph{Idea.} The structures $\CFI_I[G,\Z_{2^i},\lambda]$ of~\cite{DGL23} encode a system of linear equations over $\Z_{2^i}$ with one gadget per vertex of a base graph $G$; the system is solvable exactly when $\sum\lambda=0$, and for every $k$ a solvable and an unsolvable one agree on $\LA^k(\PP)$~\cite{Lic23,DGL23}. A first-order interpretation $\Phi$ of dimension $3$ turns such a structure into an instance of $\mathrm{CSP}(T)$ that says ``choose an element in each gadget; chosen elements of adjacent gadgets are compatible''. The only difficulty is ``choose at least one'' over a gadget of unbounded size with a fixed Boolean template: it is written as a chain of binary ORs that walks through the gadget along the cyclic successor on $\Z_{2^i}$ that the structure itself defines, one neighbor of the base vertex at a time (Section~\ref{sec:red}). The dimension and the number of variables of the reduction must be bounded independently of $i$: the ring $\Z_{2^i}$ of the hard pair for $K$ variables is known only once $K$ is fixed, and $K$ is fixed by these bounds. The reduction given here is in fact the same for every $i$. A transfer lemma for interpretations (Lemma~\ref{lem:transfer}) then carries $\LA^{3k+w}(\PP)$-equivalence of the sources, where $w$ is the number of variables used by the formulas of the reduction, to $\LA^k(\PP)$-equivalence of the images. Theorem~\ref{thm:main} then follows by a standard step of the algebraic approach to CSPs: $T$ is homomorphically equivalent to a structure defined in a power of $B$ by primitive positive formulas, that is, existentially quantified conjunctions of atoms (Section~\ref{sec:all}, Step~1), and the resulting reduction is an interpretation with a congruence.

\paragraph{Credit.} The equivalent pairs are Lichter's~\cite[Thm.~67]{Lic23}, extended to all primes by Dawar, Gr\"adel and Lichter~\cite[Thm.~7]{DGL23}; the logics $\LA^k(Q)$ and their relation to $\IM_{k,Q}$ are from~\cite{DGP19}; pp-constructions and the Taylor and WNU criteria are used as stated in the survey of Barto, Krokhin and Willard~\cite{BKW17}. Section~\ref{sec:all} follows the transfer along logical reductions that Atserias, Bulatov and Dawar made for counting logic~\cite[Sect.~4, Cor.~16]{ABD07}. Deposits by two groups of authors, not refereed, state the consequence for rank logic: Peng and Wu~\cite[Thm.~1.2]{PW26a}, \cite{PW26b} for every template without a WNU polymorphism and rank logic in which each sentence uses finitely many characteristics, and Baiandin~\cite[Thm.~B]{Bai26} for Boolean templates and every set of characteristics. The prime-field analog of our reduction step is the first-order ternarization of Peng and Wu~\cite[Lemma~4.1]{PW26a}, from the CFI structures over $\F_p$ to a coset CSP over $\F_p$, one template for each $p$; their proof of~\cite[Thm.~1.2]{PW26a} chooses a prime outside the finitely many characteristics of a given sentence, so it does not give agreement for all primes at once. Here one fixed Boolean template serves every ring $\Z_{2^i}$ with $i\ge2$, and the CFI pairs over $\Z_{2^i}$ agree for all primes at once. To our knowledge, Theorems~\ref{thm:main} and~\ref{thm:T} and the reduction of Theorem~\ref{thm:red} are new.

\section{Logics, interpretations and the structures}\label{sec:prelim}

\paragraph{The logics $\LA^k(Q)$~\cite[Sect.~3.2]{DGP19}.} Let $p$ be a prime. An $m$-ary \emph{linear-algebraic operator} over $\F_p$ is a function $f$ that assigns a natural number to every $m$-tuple of square matrices over $\F_p$ with a common finite index set, such that $f(M_1,\dots,M_m)=f(SM_1S^{-1},\dots,SM_mS^{-1})$ for every invertible $S$ (between possibly different index sets of the same size). The formulas of $\LA$ are built from atoms $x=y$ and $R(x_1,\dots,x_r)$ by negation, conjunction and disjunction over arbitrary sets of formulas, existential quantification, and \emph{algebraic quantifiers}: if $f$ is an $m$-ary operator over $\F_p$, $t,\ell\in\mathbb N$ with $\ell\ge1$, $\bar x\bar y$ is a tuple of $2\ell$ distinct variables and $\chi_1,\dots,\chi_m$ are formulas, then $\mathsf Q^{t,\ell}_f\bar x\bar y\,(\chi_1,\dots,\chi_m)$ is a formula that binds $\bar x\bar y$. It holds in a structure $A$ under an assignment $s$ if $f(M_1,\dots,M_m)\ge t$, where $M_i$ is the $A^\ell\times A^\ell$ matrix with $M_i[\bar a,\bar b]=1$ if $A\models\chi_i[s,\bar x\mapsto\bar a,\bar y\mapsto\bar b]$ and $0$ otherwise. $\LA^k(Q)$ consists of the formulas with at most $k$ distinct variables whose operators are over fields $\F_p$ with $p\in Q$. (In~\cite{DGP19} an algebraic quantifier may be applied to an interpretation with relativization and congruence; the form above is the one in which~\cite[Thm.~3.2]{DGP19} is proved, and it is the one used here.)

For structures $A,A'$ we write $A\IM_{k,Q}A'$ if $A$ and $A'$ satisfy the same sentences of $\LA^k(Q)$. For tuples in one structure this is the invertible-map equivalence of Dawar and Holm by~\cite[Thm.~3.2]{DGP19}, \cite[Thm.~1]{DGL23}. Since $\LA^k(Q)\subseteq\LA^k(\PP)$, $A\IM_{k,\PP}A'$ implies $A\IM_{k,Q}A'$. We write $\LA^k(Q)[\sigma]$ for the formulas of $\LA^k(Q)$ in a signature $\sigma$.

\paragraph{Interpretations.} Let $\sigma,\tau$ be relational signatures. A \emph{$d$-dimensional interpretation} $\Psi$ of $\tau$ in $\sigma$ consists of $\sigma$-formulas $\delta(\bar x)$, $\approx(\bar x,\bar y)$ and $\psi_R(\bar x_1,\dots,\bar x_r)$ for each $R\in\tau$ of arity $r$, where all tuples have length $d$. For a $\sigma$-structure $A$ such that $\delta^A\neq\emptyset$, $\approx^A$ is an equivalence relation on $\delta^A$ and each $\psi_R^A$ restricted to $\delta^A$ is a union of products of $\approx^A$-classes, $\Psi(A)$ is the $\tau$-structure with universe $\delta^A/{\approx^A}$ and $R^{\Psi(A)}=\{([\bar a_1],\dots,[\bar a_r]):\bar a_j\in\delta^A,\ A\models\psi_R[\bar a_1,\dots,\bar a_r]\}$. The formula $\approx$ is the \emph{congruence} of $\Psi$, and $\Psi$ has no congruence if $\approx$ is $\bar x=\bar y$; restricting the tuples to those that satisfy the domain formula $\delta$ is called \emph{relativization}.

\paragraph{The structures~\cite[Sect.~2]{DGL23}.} Let $G=(V,E,\le)$ be a finite connected graph with a linear order on $V$ in which every vertex has degree at least $3$, let $i\ge2$, and let $\lambda:E\to\Z_{2^i}$. Write $N(u)$ for the set of neighbors of $u$, ordered by $\le$. For $u\in V$ let
\[
B_u=\Bigl\{a\in\Z_{2^i}^{N(u)}:\ \textstyle\sum_{v\in N(u)}a(v)=0\Bigr\},
\]
and let $\mathcal B$ be the disjoint union of the gadgets $B_u$; for $a\in B_u$ write $u(a)=u$. The structure $A=\CFI_I[G,\Z_{2^i},\lambda]$ has universe $\mathcal B$ and relations $N,C,I,\preccurlyeq$ as follows. For $a,b\in\mathcal B$ let
\[
\Cset(a,b)=\{(u,v):\ a,b\in B_u,\ v\in N(u),\ a(v)+1=b(v)\}.
\]
$C$ is the $4$-ary relation with $C(a,b,a',b')$ if $\Cset(a,b)\le\Cset(a',b')$, where $\le$ is extended to sets of pairs of vertices~\cite[p.~5]{DGL23}. In Lichter's definition of these structures the extension is lexicographic, first to tuples of vertices and then to sets of tuples~\cite[Sect.~5]{Lic23}, so it is a linear order on sets of pairs, and
\[
C(a,b,a',b')\wedge C(a',b',a,b)\iff \Cset(a,b)=\Cset(a',b').\tag{$*$}
\]
Only $(*)$ is used below. $N$ is defined in the same way from the agreement relations $a(v)=b(v)$ and is not used below. Further, $I=\{(a,b)\in B_u\times B_v:\ \{u,v\}\in E,\ a(v)+b(u)=\lambda(\{u,v\})\}$, and $\preccurlyeq$ is the preorder that compares gadgets: $a\preccurlyeq b$ if $u(a)\le u(b)$. Thus $N$, $C$, $I$ and $\preccurlyeq$ are the relations $R_I$, $R_C$, $R_{E,0}$ and $\preceq$ of Lichter's structure with twist function $\lambda$~\cite[Sect.~5]{Lic23}, and $A$ is a reduct of it. The relation symbol $I$ and the subscript in $\CFI_I$ have nothing to do with the instances $I$, $J$, $I_k$, $J_k$ of constraint satisfaction problems.

\begin{theorem}[\cite{Lic23,DGL23}]\label{thm:pairs}
For every $K\ge2$ there are a connected ordered graph $G$ in which every vertex has degree at least $3$ and an $i\ge2$ such that $\CFI_I[G,\Z_{2^i},\lambda]\IM_{K,\PP}\CFI_I[G,\Z_{2^i},\lambda']$ for all $\lambda,\lambda':E\to\Z_{2^i}$ with $\sum\lambda'=\sum\lambda+2^{i-1}$.
\end{theorem}

\emph{Remark} (on the source of Theorem~\ref{thm:pairs}; not needed to follow the proofs). This is~\cite[Thm.~7]{DGL23}, which is stated with ``there exist $\lambda,\lambda'$''; its proof gives the form above. The proof combines~\cite[Lemma~8]{DGL23}, a restatement of Lichter's theorem~\cite[Thm.~67]{Lic23} (theorem numbering of arXiv v5) with ``there exist $\lambda,\lambda'$'', and~\cite[Lemmas~9 and~10]{DGL23}. Lichter's theorem holds for every pair of twist functions $f,g$ with $\sum g=\sum f+2^{q-1}$, where $\Z_{2^q}$, $q\ge2$, is the ring chosen in its proof~\cite[Sect.~9.3]{Lic23}; it passes to the reducts $\CFI_I$, so Lemma~8 of~\cite{DGL23} holds for every such pair, and Lemmas~9 and~10 of~\cite{DGL23} are stated for every pair $\lambda,\lambda'$. The base graph in~\cite[proof of Thm.~7]{DGL23} is a regular graph of odd degree at least $7$ that is at least $(K+3)$-connected. Lemma~10 of~\cite{DGL23} is proved by an induction over formulas of $\LA^K(\PP)$ evaluated on both structures, so its conclusion is agreement on $\LA^K(\PP)$-sentences, the reading of $\IM_{K,\PP}$ fixed above.

\section{Transfer through interpretations}\label{sec:transfer}

\begin{lemma}\label{lem:transfer}
Let $Q$ be a set of primes, and let $\Psi=(\delta,\approx,(\psi_R)_{R\in\tau})$ be a $d$-dimensional interpretation of $\tau$ in $\sigma$ whose formulas are in $\LA^w(Q)[\sigma]$. For every $k\ge1$ and every formula $\varphi(x_1,\dots,x_k)$ of $\LA^k(Q)[\tau]$ there is a formula $\varphi^\Psi(\bar x_1,\dots,\bar x_k)$ of $\LA^{dk+w}(Q)[\sigma]$ such that for every $\sigma$-structure $A$ for which $\Psi(A)$ is defined and all $\bar a_1,\dots,\bar a_k\in\delta^A$,
\[
A\models\varphi^\Psi[\bar a_1,\dots,\bar a_k]\iff\Psi(A)\models\varphi[[\bar a_1],\dots,[\bar a_k]].
\]
Consequently, if $\Psi(A)$ and $\Psi(A')$ are defined and $A\IM_{dk+w,Q}A'$, then $\Psi(A)\IM_{k,Q}\Psi(A')$.
\end{lemma}

\begin{proof}
Use $dk$ ``pool'' variables, a block $\bar x_j$ of $d$ of them for each $x_j$, and $w$ ``reserve'' variables. In each formula of $\Psi$, rename the bound variables into the reserve variables; its free variables are replaced by pool blocks. Define $\varphi^\Psi$ by induction: $R(x_{j_1},\dots,x_{j_r})^\Psi=\psi_R(\bar x_{j_1},\dots,\bar x_{j_r})$, $(x_j=x_{j'})^\Psi={\approx}(\bar x_j,\bar x_{j'})$, $(\exists x_j\varphi)^\Psi=\exists\bar x_j(\delta(\bar x_j)\wedge\varphi^\Psi)$, and the Boolean connectives commute with the translation. Atoms are correct because $\psi_R$ is $\approx$-invariant, and the connectives and $\exists$ are immediate.

The only case that needs work is an algebraic quantifier. On $\Psi(A)$ its matrices are indexed by $\ell$-tuples of $\approx$-classes, but on $A$ a formula produces matrices indexed by $d\ell$-tuples of elements; so the new operator $\hat f$ below receives the matrix of $\approx$ as an extra first argument and uses it to pass from tuples to classes. Let $\varphi=\mathsf Q^{t,\ell}_f\bar x\bar y\,(\chi_1,\dots,\chi_m)$ with $f$ over $\F_p$, $p\in Q$, where $\bar x=(x_{\alpha_1},\dots,x_{\alpha_\ell})$ and $\bar y=(x_{\beta_1},\dots,x_{\beta_\ell})$. Let $\tilde x=\bar x_{\alpha_1}\cdots\bar x_{\alpha_\ell}$ and $\tilde y=\bar x_{\beta_1}\cdots\bar x_{\beta_\ell}$ (tuples of $d\ell$ pool variables), $\Delta(\tilde x,\tilde y)=\bigwedge_{j\le\ell}(\delta(\bar x_{\alpha_j})\wedge\delta(\bar x_{\beta_j}))$, and put
\[
\varphi^\Psi=\mathsf Q^{t+1,d\ell}_{\hat f}\,\tilde x\tilde y\,\Bigl(\Delta\wedge\textstyle\bigwedge_{j\le\ell}{\approx}(\bar x_{\alpha_j},\bar x_{\beta_j}),\ \Delta\wedge\chi_1^\Psi,\ \dots,\ \Delta\wedge\chi_m^\Psi\Bigr),
\]
where the $(m+1)$-ary operator $\hat f$ over $\F_p$ is defined as follows. Given square matrices $E,M_1,\dots,M_m$ over $\F_p$ with index set $X$, let $\hat f(E,M_1,\dots,M_m)=0$ unless $E\neq0$ and $\ker E\subseteq\ker M_i$ and $\operatorname{im}M_i\subseteq\operatorname{im}E$ for all $i$. In that case $E$ induces an isomorphism $\varepsilon:\F_p^X/\ker E\to\operatorname{im}E$, each $M_i$ induces a linear map $\mu_i:\F_p^X/\ker E\to\operatorname{im}E$, and we set $\hat f(E,M_1,\dots,M_m)=f(\varepsilon^{-1}\mu_1,\dots,\varepsilon^{-1}\mu_m)+1$, evaluating $f$ in any basis of $\F_p^X/\ker E$. This does not depend on the basis because $f$ is similarity-invariant, and $\hat f$ is similarity-invariant: an invertible $S$ maps kernels and images to the kernels and images of the conjugated matrices and induces maps $\bar S$ on the quotients with $\varepsilon'^{-1}\mu_i'=\bar S\varepsilon^{-1}\mu_i\bar S^{-1}$. So $\hat f$ is a linear-algebraic operator over $\F_p$. The formula $\varphi^\Psi$ has at most $dk+w$ variables, since $2d\ell\le dk$.

Fix values in $\delta^A$ for the pool blocks of the free variables of $\varphi$ (the parameters), let $X=A^{d\ell}$, let $\mathcal C$ be the set of classes of the componentwise relation $\approx^A$ on $(\delta^A)^\ell$, which is in bijection with $\Psi(A)^\ell$, and let $N_i$ be the $\mathcal C\times\mathcal C$ matrix of $\chi_i$ on $\Psi(A)$. Let $U:\F_p^{\mathcal C}\to\F_p^X$ map $e_c$ to the indicator vector $1_c$. The matrices that $\varphi^\Psi$ sees on $A$ are $E=UU^{\mathsf T}$ (its entry at $(\tilde a,\tilde b)$ is $1$ exactly when $\tilde a$ and $\tilde b$ lie in one class of $\mathcal C$, which is what the first formula says) and, by induction, $M_i=UN_iU^{\mathsf T}$. The classes are nonempty and disjoint, so $U$ is injective and $U^{\mathsf T}$ is onto; hence $\ker E=\ker U^{\mathsf T}\subseteq\ker M_i$, $\operatorname{im}M_i\subseteq\operatorname{im}U=\operatorname{im}E$, and $E\neq0$. If $\bar u:\F_p^X/\ker E\to\F_p^{\mathcal C}$ is the isomorphism induced by $U^{\mathsf T}$, then $\varepsilon=U\bar u$ and $\mu_i=UN_i\bar u$, so $\varepsilon^{-1}\mu_i=\bar u^{-1}N_i\bar u$. Thus $(\varepsilon^{-1}\mu_i)_i$ is simultaneously similar to $(N_i)_i$, $\hat f(E,M_1,\dots,M_m)=f(N_1,\dots,N_m)+1$, and $\varphi^\Psi$ holds exactly when $\varphi$ holds in $\Psi(A)$. The last sentence of the lemma follows by applying the translation to sentences.
\end{proof}

\emph{Remark.} When $\approx$ is equality, $\varepsilon^{-1}\mu_i$ is the restriction of $M_i$ to the coordinates in $(\delta^A)^\ell$. The operator of~\cite[Sect.~3.3]{DGP19} that removes relativization and congruence from an algebraic quantifier is not used here, because it is described by the shape of the matrices (diagonal, block-diagonal after a permutation of rows and columns), and shape is not preserved by similarity: conjugating $\mathrm{diag}(1,0)$ by $\bigl(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\bigr)$ gives $\bigl(\begin{smallmatrix}1&-1\\0&0\end{smallmatrix}\bigr)$. The operator $\hat f$ above is defined from the kernels and images of the matrices and the maps $\varepsilon^{-1}\mu_i$ they induce, and conjugation by an invertible matrix transports all of these, as shown above.

\section{The reduction}\label{sec:red}

Fix $A=\CFI_I[G,\Z_{2^i},\lambda]$ with $G$, $i$ as in Section~\ref{sec:prelim}. For $a\in B_u$ and $v\in N(u)$, $a(v)$ is the coordinate of $a$ at $v$, and $\mathbf 1_v\in\Z_{2^i}^{N(u)}$ the vector with $1$ at $v$ and $0$ elsewhere. The following formulas are first-order in the signature $\{N,C,I,\preccurlyeq\}$. Vertices of $G$ are not elements of $A$: a formula refers to a vertex $v$ through any element $c$ of the gadget $B_v$, and its meaning depends only on $v=u(c)$. In $\pr{Eq}(a,b;c)$, for example, $c$ only names the coordinate $v$ at which $a$ and $b$ are compared.

\begin{lemma}\label{lem:pred}
For all $a,b,c,e\in\mathcal B$, with $u=u(a)$, the formulas below mean what is stated on the right; where $c$ occurs, $v=u(c)$.
\begin{enumerate}[(1)]
\item $\pr{Gad}(a,b):=a\preccurlyeq b\wedge b\preccurlyeq a$: $\ u(b)=u$. $\quad\pr{Bef}(a,b):=a\preccurlyeq b\wedge\neg\, b\preccurlyeq a$: $\ u(a)<u(b)$.
\item $\pr{Adj}(a,c):=\neg\pr{Gad}(a,c)\wedge\exists a'\exists c'(\pr{Gad}(a,a')\wedge\pr{Gad}(c,c')\wedge I(a',c'))$: $\ v\in N(u)$.
\item $\pr{Eq}(a,b;c):=\pr{Gad}(a,b)\wedge\pr{Adj}(a,c)\wedge\forall c'(\pr{Gad}(c',c)\to(I(a,c')\leftrightarrow I(b,c')))$: $\ u(b)=u$, $v\in N(u)$, $a(v)=b(v)$.
\item $\pr{Agr}(a,b;c):=\pr{Gad}(a,b)\wedge\forall c'(\pr{Adj}(a,c')\wedge\pr{Bef}(c',c)\to\pr{Eq}(a,b;c'))$: $\ u(b)=u$ and $a(w)=b(w)$ for every $w\in N(u)$ with $w<v$.
\item $\pr{First}(a,c)$, $\pr{Last}(a,c)$, $\pr{Next}(a,c,c')$: $v$ is the least, the greatest neighbor of $u$, and $v,u(c')$ are consecutive neighbors of $u$ with $v<u(c')$ (first-order from $\pr{Adj}$ and $\pr{Bef}$).
\item $\pr{Two}(a,b;c,e):=\pr{Adj}(a,c)\wedge\pr{Adj}(a,e)\wedge\neg\pr{Gad}(c,e)\wedge\neg\pr{Eq}(a,b;c)\wedge\neg\pr{Eq}(a,b;e)\wedge\forall c'(\pr{Adj}(a,c')\wedge\neg\pr{Gad}(c',c)\wedge\neg\pr{Gad}(c',e)\to\pr{Eq}(a,b;c'))$: $\ u(b)=u$ and $a,b$ differ exactly at the two neighbors $v$ and $u(e)$.
\item $\pr{Same}(a,b,a',b'):=C(a,b,a',b')\wedge C(a',b',a,b)$: $\ \Cset(a,b)=\Cset(a',b')$.\newline $\pr{Ne}(a,b):=\neg\pr{Same}(a,b,a,a)$: $\ \Cset(a,b)\ne\emptyset$.
\item $\pr{Succ}(a,b;c):=\pr{Gad}(a,b)\wedge\exists a'b'e\,a''b''e''\,[\pr{Eq}(a,a';c)\wedge\pr{Eq}(b,b';c)\wedge\pr{Two}(a',b';c,e)\wedge\pr{Ne}(a',b')\wedge{}$\newline$\pr{Two}(a'',b'';c,e'')\wedge\neg\pr{Gad}(e,e'')\wedge\pr{Same}(a',b',a'',b'')]$: $\ u(b)=u$, $v\in N(u)$ and $b(v)=a(v)+1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) is the definition of $\preccurlyeq$. (2): $I$ only joins elements of adjacent gadgets, and if $v\in N(u)$, then for any $a'\in B_u$ there is $c'\in B_v$ with $c'(u)=\lambda(\{u,v\})-a'(v)$, since $\deg v\ge2$ leaves a coordinate to restore the sum $0$. (3): for $c'\in B_v$, $I(a,c')$ holds iff $c'(u)=\lambda(\{u,v\})-a(v)$. If $a(v)\ne b(v)$, any element $c'\in B_v$ with $c'(u)=\lambda(\{u,v\})-a(v)$ satisfies $I(a,c')$ and not $I(b,c')$; if $a(v)=b(v)$ the equivalence holds for all $c'$. (4) and (5) follow from (1)--(3). (6): $\pr{Eq}$ contains $\pr{Gad}(a,b)$, so if $u(b)\ne u$ the universal clause fails at a third neighbor of $u$, which exists as $\deg u\ge3$; the rest is (3). (7) is $(*)$, and $\Cset(a,a)=\emptyset$.

(8): The relation $C$ enters only through $\pr{Same}$. $\pr{Succ}$ uses two moves inside $B_u$ that change the coordinate $v$ by the same amount and compensate at two different neighbors $w\ne w''$; their $\Cset$-sets can be equal and nonempty only if both are $\{(u,v)\}$, that is, only if the change at $v$ is $+1$. For example, for $i=2$, $N(u)=\{v_1<v_2<v_3\}$ and elements of $B_u$ written as $(a(v_1),a(v_2),a(v_3))$, $\Cset((0,0,0),(1,3,0))=\Cset((0,0,0),(1,0,3))=\{(u,v_1)\}$, while $\Cset((0,0,0),(3,1,0))=\{(u,v_2)\}$. In detail, let $a',b'\in B_u$ differ exactly at two neighbors $v,w$ of $u$, and put $\eta=b'(v)-a'(v)\ne0$. The sum condition gives $b'(w)-a'(w)=-\eta$. Since $2^i\ge4$, $1\ne-1$, so $\Cset(a',b')$ is $\{(u,v)\}$ if $\eta=1$, $\{(u,w)\}$ if $\eta=-1$, and empty otherwise. Suppose $u(b)=u$ and $b(v)=a(v)+1$. Take $a'=a''=a$, $b'=a+\mathbf 1_v-\mathbf 1_w$ and $b''=a+\mathbf 1_v-\mathbf 1_{w''}$ for two further neighbors $w\ne w''$ of $u$ (degree $\ge3$), with $e,e''$ in $B_w,B_{w''}$; all conjuncts hold, with $\Cset(a',b')=\Cset(a'',b'')=\{(u,v)\}$, and $b'(v)=b(v)$. Conversely, the witnesses satisfy $a'\in B_u$, $a'(v)=a(v)$, $b'(v)=b(v)$, and $\Cset(a',b')$ is a nonempty subset of $\{(u,v),(u,w)\}$ with $w=u(e)$. It equals $\Cset(a'',b'')\subseteq\{(u'',v),(u'',w'')\}$, where $u''=u(a'')$ and $w''=u(e'')\ne w$. A nonempty set of pairs determines its first component, so $u''=u$, and the common singleton is $\{(u,v)\}$. Hence $b'(v)=a'(v)+1$, that is, $b(v)=a(v)+1$.
\end{proof}

\paragraph{Agreement sets.} For $\pr{Adj}(a,c)$, with $u=u(a)$ and $v=u(c)$, let $F(a,c)=\{b:\pr{Agr}(a,b;c)\}$, the elements of $B_u$ that agree with $a$ at every neighbor of $u$ before $v$. If $v$ is the greatest neighbor, $F(a,c)=\{a\}$ by the sum condition. Otherwise, with $v^+$ the next neighbor and $c^+\in B_{v^+}$, $F(a,c)$ is the disjoint union over $t\in\Z_{2^i}$ of the sets $F(a_t,c^+)$, where $a_t$ is any element of $F(a,c)$ with $a_t(v)=t$; such $a_t$ exists because $v$ has a later neighbor to restore the sum, and $F(a_t,c^+)$ does not depend on the choice.

\paragraph{The instance $\Phi(A)$.} Its variables are triples of three shapes, which are disjoint by their pattern of equal entries:
\begin{itemize}[label=$\bullet$]
\item $x_a=(a,a,a)$ for $a\in\mathcal B$ (meaning: $a$ is chosen in its gadget);
\item $Y_{a,c}=(a,c,c)$ for $\pr{Adj}(a,c)$ (meaning: $\bigvee_{b\in F(a,c)}x_b$, that is, some $b\in F(a,c)$ is chosen);
\item $Z_{a,b,c}=(a,b,c)$ for $\pr{Adj}(a,c)\wedge\pr{Agr}(a,b;c)\wedge\neg\pr{Eq}(a,b;c)$ (meaning: some $b'\in F(a,c)$ with $b'(v)\in\{a(v),a(v)+1,\dots,b(v)-1\}$ is chosen, where $v=u(c)$).
\end{itemize}
The constraints are, for all $a,b,b',c,c^+\in\mathcal B$:
\begin{enumerate}[(C1)]
\item if $\pr{Last}(a,c)$: $\EQ(Y_{a,c},x_a)$;
\item if $\pr{Next}(a,c,c^+)\wedge\pr{Agr}(a,b;c)\wedge\pr{Succ}(a,b;c)$: $\EQ(Z_{a,b,c},Y_{a,c^+})$;
\item if $\pr{Next}(a,c,c^+)\wedge\pr{Agr}(a,b;c)\wedge\pr{Agr}(a,b';c)\wedge\neg\pr{Eq}(a,b;c)\wedge\neg\pr{Eq}(a,b';c)$ and $\pr{Succ}(b,b';c)$:\newline $\OR_3(Z_{a,b',c},Z_{a,b,c},Y_{b,c^+})$;
\item if $\pr{Next}(a,c,c^+)\wedge\pr{Agr}(a,b;c)\wedge\neg\pr{Eq}(a,b;c)\wedge\pr{Succ}(b,a;c)$: $\OR_3(Y_{a,c},Z_{a,b,c},Y_{b,c^+})$;
\item if $\pr{First}(a,c)$: $\ONE(Y_{a,c})$;
\item if $\pr{Adj}(a,b)\wedge\neg I(a,b)$: $\NAND(x_a,x_b)$.
\end{enumerate}
This is a $3$-dimensional first-order interpretation $\Phi$ of the signature of $T$ in that of $A$, without congruence, and its formulas do not depend on $G$, $i$ or $\lambda$. The instance $\Phi(A)$ has at most $|\mathcal B|^3$ variables. Explicitly, its domain formula is the disjunction of the three shape conditions above, its equivalence is equality of triples, and for each relation $R$ of $T$ the formula $\psi_R$ is the disjunction, over the constraints among (C1)--(C6) that use $R$, of their conditions together with the shapes of their arguments; for example, $\psi_{\ONE}(\bar x)$ says that $\bar x=(a,c,c)$ with $\pr{First}(a,c)$.

\paragraph{Example.} Let $u$ have neighbors $v_1<v_2<v_3$, let $i=2$, let $a\in B_u$, and take $c_j\in B_{v_j}$. Then $|B_u|=16$, $F(a,c_1)=B_u$, $F(a,c_2)=\{b\in B_u:b(v_1)=a(v_1)\}$ has $4$ elements, and $F(a,c_3)=\{a\}$. By (C1), $Y_{a,c_3}=x_a$. At $v_2$, let $b_t$ be the element of $F(a,c_2)$ with $b_t(v_2)=a(v_2)+t$. Then (C2) gives $Z_{a,b_1,c_2}=x_a$; (C3) gives $Z_{a,b_2,c_2}=Z_{a,b_1,c_2}\vee x_{b_1}$ and $Z_{a,b_3,c_2}=Z_{a,b_2,c_2}\vee x_{b_2}$; and (C4) gives $Y_{a,c_2}=Z_{a,b_3,c_2}\vee x_{b_3}$, the OR of the four $x_b$ with $b\in F(a,c_2)$. The same chain at $v_1$, now with $b_t\in B_u$ chosen with $b_t(v_1)=a(v_1)+t$ and with $Y_{b_t,c_2}$ in place of $x_{b_t}$, makes $Y_{a,c_1}$ the OR of all $16$ variables $x_b$ with $b\in B_u$, and (C5) requires that one of them is $1$.

\begin{theorem}\label{thm:red}
For every $A=\CFI_I[G,\Z_{2^i},\lambda]$ with $G$ connected, ordered and of minimum degree at least $3$, and $i\ge2$, the instance $\Phi(A)$ of $\mathrm{CSP}(T)$ is satisfiable if and only if $\sum_{e\in E}\lambda(e)=0$.
\end{theorem}

\begin{proof}
Suppose $s$ is a satisfying assignment. We show $s(Y_{a,c})=\bigvee_{b\in F(a,c)}s(x_b)$ for all $Y_{a,c}$, by downward induction on the position of $v$ in $N(u)$. For the last neighbor this is (C1). Let $v$ not be last and assume the claim at $v^+$. For $Z_{a,b,c}$ let $m$ be the representative of $b(v)-a(v)$ in $\{1,\dots,2^i-1\}$. By induction on $m$, $s(Z_{a,b,c})=\bigvee_{t}\bigvee_{b'\in F(a_t,c^+)}s(x_{b'})$ over $t=a(v),a(v)+1,\dots,b(v)-1$: for $m=1$ by (C2) and Lemma~\ref{lem:pred}(8); for $m\ge2$ take $b^-\in F(a,c)$ with $b^-(v)=b(v)-1$, so (C3) applies to $(b^-,b)$ and gives $s(Z_{a,b,c})=s(Z_{a,b^-,c})\vee s(Y_{b^-,c^+})$, with $F(b^-,c^+)=F(a_{b(v)-1},c^+)$. Finally take $b\in F(a,c)$ with $b(v)=a(v)-1$; (C4) gives $s(Y_{a,c})=s(Z_{a,b,c})\vee s(Y_{b,c^+})$, which is the OR over all $t$, i.e.\ over $F(a,c)$.

For each $u$ and its least neighbor $v$, $F(a,c)=B_u$, so (C5) gives some $b_u\in B_u$ with $s(x_{b_u})=1$. For every edge $\{u,v\}$, (C6) forces $I(b_u,b_v)$, i.e.\ $b_u(v)+b_v(u)=\lambda(\{u,v\})$. Summing over the edges, $\sum_e\lambda(e)=\sum_u\sum_{v\in N(u)}b_u(v)=0$.

Conversely, let $\sum\lambda=0$. Choose $b_u\in B_u$ with $b_u(v)+b_v(u)=\lambda(\{u,v\})$ for every edge: fix a spanning tree, split $\lambda$ arbitrarily on the other edges, and fix the tree edges from the leaves inwards, each leaf's sum condition determining its tree edge; at the root the sum is $0$ because all other gadgets have sum $0$ and $\sum\lambda=0$. Put $s(x_a)=1$ iff $a=b_{u(a)}$, and give every $Y$ and $Z$ the value of the OR it stands for. Then (C1)--(C4) are the decompositions of the paragraph on agreement sets, (C5) holds because $b_u\in B_u$ is chosen, and (C6) holds because two chosen elements of adjacent gadgets are $I$-related.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:T}]
Let $w$ be the largest number of variables in a formula of $\Phi$, and $K=3k+w$. Take $G$ and $i\ge2$ from Theorem~\ref{thm:pairs} for $K$, $\lambda\equiv0$, and $\lambda'$ equal to $2^{i-1}$ on one edge and $0$ elsewhere. Then $\CFI_I[G,\Z_{2^i},0]\IM_{K,\PP}\CFI_I[G,\Z_{2^i},\lambda']$, and by Lemma~\ref{lem:transfer} the instances $I_k=\Phi(\CFI_I[G,\Z_{2^i},0])$ and $J_k=\Phi(\CFI_I[G,\Z_{2^i},\lambda'])$ satisfy $I_k\IM_{k,\PP}J_k$. By Theorem~\ref{thm:red}, $I_k$ is satisfiable and $J_k$ is not, since $2^{i-1}\ne0$ in $\Z_{2^i}$.
\end{proof}

\section{All templates without a WNU polymorphism}\label{sec:all}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Plan. Steps~1 and~2 give the usual reduction from $\mathrm{CSP}(T)$ to $\mathrm{CSP}(B)$ by a pp\nobreakdash-construction. Step~3 writes it as an interpretation $\Psi$ with a congruence. Step~4 applies Lemma~\ref{lem:transfer} to $\Psi$ and to the pairs of Theorem~\ref{thm:T}.

\emph{Step 1: $T$ is homomorphically equivalent to a pp-power of $B$.} The terms in the next two sentences are those of~\cite{BKW17} (a language is a set of relations); later steps use only the pp-power $D$ and its formulas $\theta_R$ displayed below. Since $B$ has no WNU polymorphism, it has no Taylor polymorphism~\cite[Thm.~41]{BKW17}, so it pp-constructs the language of 3-SAT~\cite[Thm.~40]{BKW17}. That language pp-defines every Boolean language~\cite[Ex.~33]{BKW17}, $T$ included; pp-constructibility is transitive~\cite[Sect.~3.5]{BKW17}, so $B$ pp-constructs $T$, and by~\cite[Thm.~21]{BKW17} $T$ is homomorphically equivalent to a pp-power $D$ of $B$. So $D$ has universe $B^n$ for some $n$, and for each relation symbol $R$ of $T$, of arity $r$, there is a primitive positive formula
\[
\theta_R(x_{1,1},\dots,x_{n,1},\dots,x_{1,r},\dots,x_{n,r})=\exists y_1\cdots\exists y_{q_R}\ \textstyle\bigwedge_\alpha\beta_\alpha,
\]
each $\beta_\alpha$ an atom $S(\bar z)$ of $B$ or an equation $z=z'$ among the $x$'s and $y$'s, with $(\bar a_1,\dots,\bar a_r)\in R^D$ iff $B\models\theta_R(\bar a_1,\dots,\bar a_r)$. For an instance $I$ of $\mathrm{CSP}(T)$, $I\to T$ iff $I\to D$.

\emph{Step 2: the $B$-instance.} For an instance $I$ let $\mathrm{Var}(I)=(I\times[n])\cup\{(R,\bar u,s):\bar u\in R^I,\ s\le q_R\}$. For $\bar u\in R^I$ let $\pi_{\bar u}$ send $x_{j,h}$ to $(u_h,j)$ and $y_s$ to $(R,\bar u,s)$. Let $\sim$ be the equivalence relation on $\mathrm{Var}(I)$ generated by the pairs $(\pi_{\bar u}(z),\pi_{\bar u}(z'))$ for all $\bar u\in R^I$ and equations $z=z'$ of $\theta_R$. Let $\Psi_0(I)$ be the $B$-instance with universe $\mathrm{Var}(I)/{\sim}$ and $S^{\Psi_0(I)}$ the set of tuples $([\pi_{\bar u}(z_1)],\dots,[\pi_{\bar u}(z_p)])$ over all $\bar u\in R^I$ and atoms $S(z_1,\dots,z_p)$ of $\theta_R$. Then $\Psi_0(I)\to B$ iff $I\to D$: a homomorphism $h:I\to D$ and witnesses for the $y$'s give an assignment that is constant on $\sim$-classes and satisfies every atom; conversely a homomorphism $g:\Psi_0(I)\to B$ makes every $\theta_R$ true at $(g[(u_1,\cdot)],\dots)$, so $v\mapsto(g[(v,1)],\dots,g[(v,n)])$ is a homomorphism $I\to D$.

\emph{Step 3: $\Psi_0$ is an interpretation with a congruence.} Let $\Lambda=[n]\cup\{(R,s):s\le q_R\}$, enlarged by unused labels so that $L=|\Lambda|\ge3$, and identify $\Lambda$ with $[L]$. A tuple $(z_1,z_2,z_3,w_1,\dots,w_L)\in I^{3+L}$ \emph{codes the label} $\mu$ if $w_\mu$ differs from all other $w$'s and these are equal; since $L\ge3$, a tuple codes at most one label (if $\mu\ne\mu'$ both qualified, a third index $\nu$ would give $w_\mu=w_\nu=w_{\mu'}$). It codes $(v,j)$ if it codes $j\in[n]$ and $z_1=z_2=z_3=v$, and $(R,\bar u,s)$ if it codes $(R,s)$, $\bar u=(z_1,\dots,z_r)\in R^I$ and $z_{r}=\dots=z_3$; three entries suffice because every relation of $T$ has arity at most $3$. Let $\delta$ say that the tuple codes some element of $\mathrm{Var}(I)$; if $|I|\ge2$ every element has a code. Let $\rho(\bar x,\bar y)$ be the first-order formula saying that $\bar x$ and $\bar y$ code the same element of $\mathrm{Var}(I)$, or code $\pi_{\bar u}(z)$ and $\pi_{\bar u}(z')$, in either order, for some $\bar u\in R^I$ and equation $z=z'$ of $\theta_R$ (with $\bar u$ existentially quantified). Let $\approx$ be the disjunction over $m\ge0$ of ``$\bar x,\bar y\in\delta$ are joined by a $\rho$-path of length $m$'', written with a fixed number of variables by reusing them: $\rho^0(\bar x,\bar y)$ is $\delta(\bar x)\wedge\bar x=\bar y$, and $\rho^{m+1}(\bar x,\bar y)=\exists\bar z\,(\rho(\bar x,\bar z)\wedge\exists\bar x\,(\bar x=\bar z\wedge\rho^m(\bar x,\bar y)))$ uses only the blocks $\bar x,\bar y,\bar z$ and the variables of $\rho$; it is a formula of $\LA^{w'}(\PP)$ for a fixed $w'$. For each relation $S$ of $B$, $\psi_S(\bar x_1,\dots,\bar x_p)$ says that there are $\bar x'_q\approx\bar x_q$ and $\bar u\in R^I$ such that $\bar x'_1,\dots,\bar x'_p$ code $\pi_{\bar u}(z_1),\dots,\pi_{\bar u}(z_p)$ for an atom $S(z_1,\dots,z_p)$ of some $\theta_R$. This $(3+L)$-dimensional interpretation $\Psi$ has formulas in $\LA^{w_B}(\PP)$ for a number $w_B$ depending only on $B$, and $\Psi(I)\cong\Psi_0(I)$ for $|I|\ge2$, through the map sending the class of a code to the class of the element it codes.

\emph{Step 4.} Let $k\ge2$, $d'=3+L$, and $k'=d'k+w_B$. Theorem~\ref{thm:T} for $k'$ gives $I_{k'}\IM_{k',\PP}J_{k'}$ with $I_{k'}$ satisfiable and $J_{k'}$ not; both have more than one element. By Lemma~\ref{lem:transfer}, $\Psi(I_{k'})\IM_{k,\PP}\Psi(J_{k'})$, and by Steps 1--3, $\Psi(I_{k'})\cong\Psi_0(I_{k'})$ is satisfiable and $\Psi(J_{k'})$ is not. Since $\LA^k(Q)\subseteq\LA^k(\PP)$, the two instances are $\IM_{k,Q}$-equivalent for every $Q$, so the satisfiable instances are not closed under $\IM_{k,Q}$. A sentence of $\LA^\omega(\PP)$ lies in some $\LA^k(\PP)$ with $k\ge2$ and cannot separate the two instances, so it does not define $\mathrm{CSP}(B)$.
\end{proof}

\paragraph{AI use.} AI systems are not authors. The author directed the project and is responsible for this note. The results, proofs and text were produced by Anthropic's Claude models working through Claude Code. Claude Opus 5.5 found the results. Separate Claude Opus 5.5 runs re-derived each proof; one found that the step to all templates needs Lemma~\ref{lem:transfer} with a congruence. A further Claude Opus 5.5 run read the note as a referee and re-checked Lemma~\ref{lem:pred} and Theorem~\ref{thm:red} by program on small cases; its corrections are included. Claude Sonnet 5.5 searched the literature and checked the summary statements. An OpenAI model, run through the Codex command-line tool, read pre-publication drafts; every item it raised was checked, and the confirmed ones were repaired. A Google Gemini model read the near-final note as a referee; each point it raised was checked at its line, and none showed an error. These agent checks are not peer review.

\end{document}